\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[a4paper,textwidth=155mm,textheight=248mm,centering,headsep=7mm]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue,
 pdfauthor={Shuaipu Cheng},pdftitle={A quadratic bound for triples in weakly stable sets and an application to smooth numbers}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\ar}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\allowdisplaybreaks[1]
\title[Triples in weakly stable sets]{A quadratic bound for triples in weakly stable sets and an application to smooth numbers}
\author{Shuaipu Cheng}
\address{Wuhan University}
\email{2025202010032@whu.edu.cn}
\date{}
\begin{document}
\begin{abstract}
Let $A$ be a weakly stable set of integers with density $s$ in the mean on short intervals in every fixed progression. For each fixed positive step, we prove that the lower logarithmic density of three-term progressions in $A$ is at least $(s-1/4)^2/16$ when $s>1/4$. The estimate holds on every sequence of intervals with endpoint ratio tending to infinity. For $1/4\le s\le 1/2$ we construct sets satisfying the same hypotheses for which the ordinary density of triples at every fixed odd step is $2(s-1/4)^2$. At $s=1/4$ the set can be chosen to contain no three consecutive integers. The lower bound uses a quantitative form of a torus argument of lXiaoSel1. For three consecutive integers each having largest prime factor below its own square root, it gives the logarithmic lower bound $(3/4-\log 2)^2/16$.
\end{abstract}
\maketitle

\section{The threshold and the size of the lower bound}

Write $a=1_A$ for a set $A\subseteq\mathbb N$, and put
\[
 C_h(n)=a(n)a(n+h)a(n+2h),\qquad
 L_{Y,X}(f)=\frac{1}{\log(X/Y)}\sum_{Y\le n\le X}\frac{f(n)}n
 \quad(1\le Y<X).
\]
All logarithms are natural. We use two hypotheses from Tao and Ter\"av\"ainen \cite[Definitions 1.6 and 1.7]{TT}. First, $A$ is \emph{weakly stable} if there are sets $B_X$ such that, for each fixed prime $p$,
\begin{equation}\label{weak}
 \frac1X\sum_{\substack{n\le X\\p\nmid n}}|a(n)-1_{B_X}(pn)|\longrightarrow0
 \qquad(X\to\infty).
\end{equation}
Second, we require \emph{short-interval uniformity} at density $s$ for each fixed integer $q\ge1$,
\begin{equation}\label{short}
 \lim_{H\to\infty}\limsup_{X\to\infty}\frac1X\sum_{m\le X}
 \left|\frac1H\sum_{i=1}^H a(m+qi)-s\right|=0 .
\end{equation}
To pass between this and the interval formulation, split the starting points by their residue modulo $q$ and take intervals of length $qH$. Moving either endpoint by at most $q$ costs $O(1/H)$ after normalization. In particular $A$ has ordinary density $s$.

\begin{theorem}\label{lower}
Suppose \eqref{weak} and \eqref{short} hold with $s>1/4$. For every fixed integer $h\ge1$,
\begin{equation}\label{lb}
 \liminf_{\substack{X/Y\to\infty\\Y\ge1}} L_{Y,X}(C_h)
 \ \ge\ \frac{(s-1/4)^2}{16}.
\end{equation}
\end{theorem}

\begin{theorem}\label{upper}
For every $1/4\le s\le1/2$ there is a set satisfying \eqref{weak} with $B_X=A$ and satisfying \eqref{short}, for which every fixed odd $h\ge1$ has
\begin{equation}\label{ub}
 \lim_{X\to\infty}\frac1X\sum_{n\le X} C_h(n)=2(s-1/4)^2 .
\end{equation}
At $s=1/4$ one can also require $C_1(n)=0$ for all $n$.
\end{theorem}

Thus the exponent in \eqref{lb} is optimal for this class as $s\downarrow1/4$. Indeed ordinary convergence in \eqref{ub} implies convergence to the same value on all the logarithmic intervals in \eqref{lb}, by partial summation. The restriction $p\nmid n$ in \eqref{weak} matters for the examples. We make no sharpness assertion under unrestricted stability, or for smooth numbers.

\begin{corollary}\label{smooth}
Let $P^+(n)$ be the largest prime factor, with $P^+(1)=1$. For $a(n)=1_{\{P^+(n)<\sqrt n\}}$, the left side of \eqref{lb} is at least
\[
 \frac{(3/4-\log 2)^2}{16}=0.00020201519\ldots .
\]
The same lower bound holds with the common cutoff $P^+(n+ih)\le\sqrt X$ for $0\le i\le2$ and the restriction $n+2h\le X$ in the sum.
\end{corollary}
\begin{proof}
The set $Q_{0,1/2}$ of \cite[Section 6]{TT} has the two required properties with Dickman density $\rho(2)=1-\log 2$ and agrees with our strict condition. In the common-cutoff sum we lose at most $2h+1$ final terms and relax all three inequalities.
\end{proof}

\subsection*{Relation to earlier work}
Tao and Ter\"av\"ainen \cite[Theorem 1.8]{TT} obtained positive ordinary lower density for three weakly stable sets under short-interval uniformity when their densities sum to more than one. For a single repeated set, a public note of lXiaoSel1 \cite{X} gives positive ordinary lower density at step one for $s>1/4$, including the square-root application. That note already contains the cyclic spectrum estimate, iteration over the fibres of doubling and the critical pair of arcs on the circle. It proceeds through selection and removal and does not specify a numerical lower bound.

Our quantitative step is to measure the mass left outside the densest half of each fibre. A product inequality for these masses gives a lower bound at a local minimum of the first crossing time. This keeps the loss quadratic without a removal lemma. We then retain the value of the logarithmic average through the correspondence argument of \cite{TT}. Positivity in \eqref{lb} implies positive ordinary lower density. Indeed, if $u_X=X^{-1}\sum_{n\le X} C_h(n)\to0$ along a subsequence, take $Y=X/\omega$ with $\omega\to\infty$, $\omega\le X$ and $\omega u_X\to0$. This contradicts \eqref{lb}. The argument gives no numerical ordinary lower bound and no exact density for smooth triples.

For the converse we realize the circle example of \cite{X} arithmetically. McNamara \cite{McN} used logarithmic phases to disprove Hildebrand's conjecture for stable sets without the hypothesis \eqref{short}. Our construction combines two rapidly varying phases with a slower phase that chooses between them. It preserves the local progression statistics needed in \eqref{short} even on the intervals where the choice changes.

\section{A product inequality on the torus}\label{torus}

Let $G=\mathbb T^d$, where $\mathbb T=\mathbb R/\mathbb Z$, with Haar probability $\mu$. For $d\ge1$ define
\[
 Pf(z)=2^{-d}\sum_{2x=z}f(x),\qquad
 E(f)=\int_0^1\big(\mu\{f>t\}-1/2\big)_+\,dt
 \quad(0\le f\le1).
\]
Here $u_+=\max(u,0)$. By integrating level sets, $E(f)$ is the mass outside a set of measure $1/2$ on which $f$ takes its largest values, splitting a level set if necessary. It is $1$-Lipschitz in $L^1$. If $\int f=s$ then
\begin{equation}\label{conv}
 E(P^k f)\longrightarrow s/2.
\end{equation}
Indeed $\widehat{P^k f}(\xi)=\widehat f(2^k\xi)$, so Parseval gives $P^k f\to s$ in $L^2$.

For three functions $f,g,b:G\to[0,1]$ of common mean $s>1/4$, put $\delta=s-1/4$ and
\[
 J=\int_{G^2} f(x)b(x+y)g(x+2y)\,d\mu(x)\,d\mu(y).
\]
We use the following consequence of the Pollard inequality \cite[Lemma 3.1]{TT}. If $U,V,Z$ take values in $[0,1]$ with means $e,l,c$, then for $0\le t\le\min(e,l,c)$,
\begin{equation}\label{pollard}
 \int_{G^2}U(u)V(w)Z(u+w)\,du\,dw\ \ge\ t(e+l+c-1-t).
\end{equation}
Apply that lemma with coefficients $0,1,2$ and middle function $z\mapsto Z(2z)$. The endpoint pair is Haar on $G^2$, and the two cases in the lemma give the maximum of the right side over the indicated interval.

\begin{lemma}\label{prod}
Write $f_k=P^kf$, and similarly for $g,b$. Then
\begin{align}
 J&\ge 2\delta E(b_1),\label{init}\\
 J&\ge (2\delta-E(f_k)-E(g_k))_+\, E(b_{k+1})\qquad(k\ge0).\label{iter}
\end{align}
\end{lemma}
\begin{proof}
Write $U=x$, $V=x+2y$. These variables are independent Haar, and the middle point is uniform on the halves of $U+V$ given $U,V$. Thus
\[
 J=\int f(u)g(w)b_1(u+w)\,du\,dw.
\]
For a level set of $b_1$ of measure $c>1/2$, put $z=c-1/2$. Use \eqref{pollard} with $t=\min(2\delta,1/2)\le s$. The resulting bound is $t(2\delta+z-t)\ge 2\delta z$, since either $t=2\delta$ or $z\le t\le2\delta$. Integration in the level gives \eqref{init}.

Now condition on $2^k U=u,\,2^k V=w$. Given these values, $U+V$ is uniform on the $2^k$-preimages of $u+w$. Even after specifying this sum, each of $U,V$ separately is uniform on its own fibre, since every choice of $U$ determines exactly one $V$. The pointwise inequalities $fg\ge f+g-1$ and $fg\ge0$ therefore give
\begin{equation}\label{cond}
 J\ge\int(f_k(u)+g_k(w)-1)_+\,b_{k+1}(u+w)\,du\,dw .
\end{equation}
Write the first factor as the integral over $0<v<1$ of the two indicators $f_k(u)>v$ and $g_k(w)>1-v$ multiplied together. Let $e,l$ be their respective measures, $e'=\min(e,1/2)$, $l'=\min(l,1/2)$. Against a level set of $b_{k+1}$ of measure $c>1/2$, take $t=(e'+l'-1/2)_+$ in \eqref{pollard}. This is at most $\min(e,l,c)$ and gives at least $t(c-1/2)$. For $c\le1/2$ use zero. The two level integrals separate, and
\[
 \int_0^1 t\,dv\ge \big(2s-E(f_k)-E(g_k)-1/2\big)_+ .
\]
This proves \eqref{iter}.
\end{proof}

\section{Averaging over the cyclic coordinate}

Let $H=\mathbb Z/M\mathbb Z$ and $D=\{r\in H:\gcd(r,M,W)=1\}$ for positive integers $M,W$. Averages over finite sets are normalized. For functions $F_a:G\to[0,1]$ of mean $s$ on every fibre $a\in H$, define
\[
 J(a,r)=\int_{G^2}F_{a-r}(x)F_a(x+y)F_{a+r}(x+2y)\,dx\,dy .
\]
\begin{proposition}\label{cyclic}
If $s>1/4$, then for every positive integer $h$,
\[
 \mathbb E_{a\in H,r\in D}J(a,hr)\ge\delta^2/16,\qquad \delta=s-1/4 .
\]
\end{proposition}
\begin{proof}
First take $h=1$. For a zero-dimensional torus the result follows from $s^3\ge\delta^2/16$. Otherwise attach to each $a$ the finite time
\[
 \tau_a=\min\{k\ge1:E(P^kF_a)\ge\delta/2\}
\]
using \eqref{conv}. If $\tau_a\le\min(\tau_{a-r},\tau_{a+r})$, then
\begin{equation}\label{good}
 J(a,r)\ge\delta^2/2.
\end{equation}
For $\tau_a=1$ this follows from \eqref{init}. For larger $\tau_a$ apply \eqref{iter} at $k=\tau_a-1$, when both endpoint masses are below $\delta/2$.

We count such local minima, allowing ties. Let $K\lambda(a)=\mathbb E_{r\in D}\lambda(a+r)$. As in \cite{X}, every nonconstant eigenvalue is at most $1/2$. Indeed for $R=\prod_{p\mid\gcd(M,W)}p$, the step is a uniform lift of a unit modulo $R$. Characters not factoring through $R$ have eigenvalue zero. A nontrivial character factoring through $R$ gives a nonempty product of factors $-1/(p-1)$ by the Chinese remainder theorem. A positive product uses at least two primes and is at most $1/2$.

Choose $0\le\lambda(a)\le1$ of mean $1/2$ by filling the vertices in increasing time order, splitting the final weight if needed. Whenever $\lambda(a)>0$ and $\tau_b<\tau_a$ we have $\lambda(b)=1$. With $b=a+r$, the pair $(a,b)$ is exchangeable, so
\[
 \mathbb E\,\lambda(a)1_{\tau_b<\tau_a}
 =\mathbb E\,\lambda(a)\lambda(b)1_{\tau_b<\tau_a}
 \le \tfrac12\langle\lambda,K\lambda\rangle .
\]
The same holds for $a-r$. Since
$\langle\lambda,K\lambda\rangle\le1/4+\tfrac12\|\lambda-1/2\|_2^2\le3/8$,
the proportion of local minima is at least $1/2-3/8=1/8$. Now use \eqref{good}.

For general $h$, set $g=\gcd(h,M)$. Within each coset of $hH$ write $a=a_0+hj$ with $j$ uniform modulo $M/g$. The image of $D$ there under $r\mapsto r\bmod M/g$ is uniform on the residues coprime to $\gcd(M/g,W)$, by prime powers. Apply the first case to the relabelled fibres in each coset.
\end{proof}

\section{Keeping the logarithmic average in the correspondence}\label{arith}

We give the details needed to retain a nonzero value in the correspondence of \cite[Section 2]{TT}. We first pass from $B_X$ to one sequence $b$. On each block $2^j\le m<2^{j+1}$, $j\ge0$, put $b(m)=1_{B_{2^{j+1}}}(m)$. Set $b(m)=0$ for $m\le0$. For every fixed $p$,
\begin{equation}\label{oneB}
 \sum_{\substack{n\le X\\p\nmid n}}|a(n)-b(pn)|=o_p(X).
\end{equation}
Indeed the contribution from $pn$ in block $j$ is $o_p(2^j)$ by \eqref{weak}, and the blocks stop at $pX$.

\begin{lemma}\label{shortB}
The sequence $b$ satisfies \eqref{short} with the same $s$.
\end{lemma}
\begin{proof}
Fix $q$. For each fixed prime $p\nmid q$, insert $1_{p\mid m+qi}$ inside the short average of $b(m+qi)-s$. The resulting mean absolute value, with the two limits in \eqref{short} taken as upper limits, is at most $1/p^2$. In fact we may replace $b(m+qi)$ on this progression by $a((m+qi)/p)$ at cost at most $1/p^2+o(1)$ by \eqref{oneB}, counting the excluded multiples of $p^2$ trivially. The indices $i$ selected by divisibility are one class modulo $p$, so the divided arguments form a progression of step $q$ of length $H/p+O(1)$. For each class of $m\bmod p$ its first term increases by one when $m$ increases by $p$. Hence \eqref{short} gives zero for the remaining double limit.

For a finite set of these primes let $R(m)=\sum_p1_{p\mid m}$ and $K=\sum_p1/p$. In a full period $R$ has mean $K$ and variance at most $K$ by independence. Inserting $R(m+qi)/K$ into the average costs at most $K^{-1/2}$ in the limiting mean by Cauchy--Schwarz. The weighted average contributes at most $K^{-1}\sum_p p^{-2}$ by the first part. Let $K\to\infty$.
\end{proof}

Fix $h$ and choose intervals with $X/Y\to\infty$ realizing the lower limit $L$ in \eqref{lb}. Every bounded nonnegative sequence $e$ satisfies along these intervals
\begin{equation}\label{part}
 \limsup L_{Y,X}(e)\le\limsup_{x\to\infty}x^{-1}\sum_{n\le x}e(n).
\end{equation}
This follows by partial summation, bounding the initial sums beyond a fixed cutoff by $x$ times the right side plus $\varepsilon x$, then sending $\varepsilon$ to zero. It applies to the absolute errors above.

Take a subsequential weak limit of the logarithmically weighted distribution of
\[
 \big((b(m+i))_{i\in\mathbb Z},(m\bmod p)_p\big),\qquad Y\le m\le X,
\]
on the compact product of the sequence space and all prime residue spaces. Write the coordinates as $(x_i)_i$ and $(R_p)_p$. The total mass tends to one. The law is stationary under $T$ shifting $x$ to the left and adding one to the residues, since a fixed translation changes the normalized weights by $o(1)$ in total variation. The residues are independent uniform by periodicity. Write $F=x_0$ and
\[
 c(d)=\mathbb E[x_0x_dx_{2d}].
\]
By Lemma~\ref{shortB} and \eqref{part}, for every $q$ the averages $H^{-1}\sum_{i=1}^H F\circ T^{qi}$ converge to $s$ in $L^1$. For each fixed prime $p$ we also have
\begin{equation}\label{weighted}
 \big|\mathbb E[p1_{R_p=0}x_0 x_{hp}x_{2hp}]-L\big|\le 3/p.
\end{equation}
Indeed setting $m=pn$ cancels the factor $p$ and changes the endpoints by a fixed ratio (with positive integer indices understood), costing $o(1)$ after normalization. Replace $b(p(n+ih))$ by $a(n+ih)$ using \eqref{oneB} and \eqref{part}. The three excluded residue classes cost at most $3/p$.

\begin{lemma}\label{entropy}
For this stationary law,
\[
 \sum_p\frac1p\left|\mathbb E[(p1_{R_p=0}-1)x_0x_{hp}x_{2hp}]\right|^2<\infty .
\]
\end{lemma}
\begin{proof}
We include the entropy decrement calculation, following \cite{Ent,TT}. Write $P=2^j$, $Y_j=(R_p)_{P\le p<2P}$, and let $Z_j$ be the block $x_1,\ldots,x_{kP}$ with $k=4h+2$. Use Shannon entropy in nats and set $u_j=H(Z_j\mid Y_{<j})/(kP)$. Splitting the next block into two halves and using stationarity (translation permutes the conditioning residues) gives
\[
 u_j-u_{j+1}\ge \frac{I(Z_j;Y_j\mid Y_{<j})}{kP}
 \ge\frac1{kP}\sum_{P\le p<2P} I(Z_j;R_p\mid Y_{<j}).
\]
The last step uses independence of the residues and conditional subadditivity.

For one such $p$, stationarity rewrites the expectation in the claim as the expectation of
\[
 \frac1p\sum_{i=1}^p(p1_{R_p=-i}-1)x_i x_{i+hp}x_{i+2hp}.
\]
For fixed $Z_j$ this is one entry of a list in $[0,1]$ minus its mean. It has mean zero under an independent uniform residue and range of length at most one. Pinsker's inequality conditional on $Z_j,Y_{<j}$ and Cauchy--Schwarz bound the square of its expectation by $I(Z_j;R_p\mid Y_{<j})/2$. Sum with weights $1/p\le1/P$ and telescope, using $0\le u_j\le\log 2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{lower}]
From \eqref{weighted}, Lemma~\ref{entropy}, Cauchy--Schwarz and $\sum_p1/p=\infty$ we get
\[
 L=\lim_{P\to\infty}\frac{\sum_{p\le P}c(hp)/p}{\sum_{p\le P}1/p}.
\]
By \cite[Proposition 2.6]{TT} applied to $T^h$ and invariance under translations, this equals
\begin{equation}\label{W}
 \lim_{w\to\infty}\lim_{P\to\infty}
 \frac{\sum_{d\le P,\,(d,W)=1}c(hd)/d}{\sum_{d\le P,\,(d,W)=1}1/d},
 \qquad W=\prod_{p\le w}p .
\end{equation}

Here are details of the Kronecker reduction in \cite[Section 3]{TT} for the inner limit. For each $q$, the conditional expectation of $F$ on the $T^q$-invariant sigma field is $s$ by the mean ergodic theorem. The same holds simultaneously for all $q$ on almost every ergodic component of $T$, by ergodic decomposition and the pointwise ergodic theorem. It suffices by Fatou's lemma to bound the lower limit on each such component.

On an ergodic component the Kronecker factor of $T$ is characteristic for the integrated three-term averages along each progression $d=Wm+r$. Indeed the usual characteristic-factor statement applies to $T^{hW}$ with the three functions translated by $0,hr,2hr$. Its eigenfunctions lie in the Kronecker factor of $T$, since the $T$-orbit of each spans a finite-dimensional space. Equivalently one can apply the ergodic statement on the finitely many components of $T^{hW}$, extending eigenfunctions by zero. Partial summation passes this reduction to the logarithmic weights.

Approximate the projected function by conditional expectations on factors generated by finitely many eigenfunctions. These are ergodic rotations on compact abelian Lie groups, hence on $G\times\mathbb Z/M\mathbb Z$ with cyclic finite coordinate. The error in each integrated product is at most three times the $L^1$ approximation error, and the same approximation is used at all three positions. The mean on every fibre is $s$ by the $q=M$ assertion. Relabel so that the finite rotation adds one.

The residues of $d$ modulo $M$ in \eqref{W} are uniform in the limit on $D$ of Section~3, by counting classes modulo $\operatorname{lcm}(M,W)$. In each allowed class modulo this latter modulus the continuous part of the step $hd$ is Haar distributed by ergodicity of the rotation and connectedness of the torus. This applies also with logarithmic weights by partial summation. Integrated correlations are continuous in the step by $L^1$ translation continuity. With the finite centre uniform, the resulting average is exactly that of Proposition~\ref{cyclic}. Its bound survives the approximation, ergodic integration and the outer limit in \eqref{W}.
\end{proof}

\section{Realizing the critical arcs on the integers}\label{example}

We prove Theorem~\ref{upper}. For $\epsilon\in\{0,1\}$ let $I_\epsilon$ be the arc of length $s$ centred at $\epsilon/4$ in $\mathbb T$, with any fixed half-open convention. We want the local statistic at integers of parity $\epsilon$ to be membership in $I_\epsilon$. For a fixed odd step $h$ our model gives the same arc at the endpoints and the opposite arc in the middle.

\subsection*{The phases}
Write $X_j=\exp((11/10)^j)$ for $j\ge1$. Choose real parameters
\[
 X_j^{31/20}\le t_j\le2X_j^{31/20},\qquad
 X_j^{4/5}\le v_j\le2X_j^{4/5}
\]
such that, in $\mathbb T$, for each fixed prime $p$,
\begin{equation}\label{phase}
 t_j\log p\longrightarrow
 \begin{cases}-1/4 & p=2,\\ 0 & p>2,\end{cases}
 \qquad v_j\log p\longrightarrow0 .
\end{equation}
For any fixed finite list of primes their logarithms are rationally independent by unique factorization. Thus the corresponding real linear flow is equidistributed on each sequence of intervals whose lengths tend to infinity, by the character criterion. A diagonal choice over increasing finite lists and decreasing tolerances gives \eqref{phase}.

In $X_j\le n<X_{j+1}$, $j\ge2$, define
\[
 \theta(n)=\min\big(1,j^{-1}\log(n/X_j)\big),\qquad
 T(n)=
 \begin{cases}
 t_j & \{v_j\log n\}<\theta(n),\\
 t_{j-1}&\text{otherwise}.
 \end{cases}
\]
Here braces denote fractional part. Put
\[
 a(n)=1_{I_{n\bmod2}}\big(T(n)\log n\bmod 1\big)
\]
and prescribe the finitely many earlier values arbitrarily. The slower phase $v_j\log n$ changes by $o(1)$ on bounded shifts, so it can select a common frequency for a whole short pattern.

\begin{lemma}\label{equid}
Fix $q\ge1$ and a class modulo $q$. On any subinterval of $[N,2N]\cap[X_j,X_{j+1})$ with $X_j\le N<X_{j+1}$ the vectors
\[
 (t_{j-1}\log n,\ t_j\log n,\ t_{j-1}/n,\ t_j/n,\ v_j\log n)\pmod1
\]
in this class are equidistributed in the following sense. For every box the count equals its Haar measure times the number of integers in the specified class and subinterval, with error $o(N)$ uniform in the box and subinterval as $j\to\infty$.
\end{lemma}
\begin{proof}
A fixed nonzero character gives the phase $f(x)=L\log x+M/x$, with $L$ an integer combination of $t_{j-1},t_j,v_j$ and $M$ one of $t_{j-1},t_j$. The nonzero combinations have the order of their largest participating frequency because the three growth exponents in base $X_j$ are $31/22,31/20,4/5$, all distinct. We have $X_j\le N\le X_j^{11/10}$. If $L$ has a nonzero coefficient, then $N|L|\gg X_j^{9/5}$ dominates $|M|\ll X_j^{31/20}$, so $|f''(x)|\asymp |L|/N^2$ throughout the interval. If all coefficients of $L$ vanish then $|f''(x)|\asymp |M|/N^3$. In either case this scale $\lambda$ satisfies $\lambda=o(1)$ and $N^2\lambda\to\infty$. The classical second derivative estimate \cite[Theorem 2.2]{GK}, on the fixed progression, gives
\[
 \left|\sum_n \exp(2\pi i f(n))\right|\ll_q N\lambda^{1/2}+\lambda^{-1/2}=o(N).
\]
Approximation by trigonometric polynomials gives the claim for fixed boxes, and inner and outer approximation by a fixed fine grid makes it uniform in the box.
\end{proof}

\subsection*{Local joint laws}
Work on the intervals of Lemma~\ref{equid}, splitting by parity. The oscillation of $\theta$ is at most $(\log2)/j$, so we can freeze it at its initial value with $o(N)$ exceptions by the lemma. For any fixed finite set of nonnegative shifts $d$, the selector has the same value at $n$ and $n+d$ outside $o(N)$ exceptions. Indeed $v_j/N=o(1)$, so only neighborhoods of zero and of the threshold, or a bounded number of points at a block endpoint, need to be discarded. Uniformly for either active frequency $t$,
\[
 t\log(n+d)=t\log n+d\,t/n+O_d(t/N^2)=t\log n+d\,t/n+o(1).
\]
The fifth component in Lemma~\ref{equid} is independent in the limit of the other four. Both possible pairs of intercept and slope are Haar on $\mathbb T^2$. Hence, up to $o(N)$ in counts, the joint law at these shifts in parity class $\epsilon$ is
\begin{equation}\label{model}
 \left(1_{I_{(\epsilon+d)\bmod2}}(U+dV)\right)_d,\qquad
 (U,V)\ \text{Haar on }\mathbb T^2 .
\end{equation}
For precision one may first discard a fixed narrow strip along each arc boundary and then shrink its width. All boundaries in the phase variables have Haar measure zero, and the selector threshold ranges over a compact interval with the uniform box estimate. Thus the errors are uniform in the subinterval. Summing over dyadic pieces gives the same law for initial intervals as their lengths tend to infinity. Indeed the pieces of $[X_j,X_{j+1})$ may start at $2^kX_j$ and end at the next such point or at the block end. Their starting scales sum to $O(X)$ up to $X$, since consecutive block endpoints eventually grow by a factor exceeding two.

For distinct $d,e$, the map $(U,V)\mapsto(U+dV,U+eV)$ is a surjective torus homomorphism. The indicators in \eqref{model} are therefore pairwise independent of mean $s$. Taking $d=q,2q,\ldots,Hq$ shows that the limiting mean square of the error in \eqref{short} is $s(1-s)/H$. This proves \eqref{short}.

\subsection*{Dilations}
Fix a prime $p$ and restrict to $p\nmid n$. If $n,pn$ are in the same block, the two thresholds differ by at most $(\log p)/j$ and the selector phases differ by $o(1)$ modulo one by \eqref{phase}. Lemma~\ref{equid} again bounds the exceptional count by $o(N)$ on each piece. If $n<X_{j+1}\le pn$ with $n$ in block $j$, then for large $j$ the threshold at $n$ is one, while $pn$ lies in block $j+1$ with threshold at most $(\log p)/(j+1)$. The phase $v_{j+1}\log(pn)$ is uniform on this crossing range up to $o(X_{j+1})$ in counts, by Lemma~\ref{equid} in the new block on multiples of $p$, using $O_p(1)$ dyadic pieces. Whenever the crossing is encountered below $X$, we have $X_{j+1}\le pX$. Hence the same frequency $t_j$ is used on both sides outside exceptions of total density zero.

For odd $p$ the parity is unchanged and the selected phase moves by $o(1)$ modulo one. For $p=2$, $n$ is odd, and the phase moves by $-1/4+o(1)$, exactly the required change of arc centre up to $o(1)$. The boundary errors have density zero by the phase estimates. This proves \eqref{weak} with $B_X=A$.

\subsection*{Counting the triples}
For odd $h$ use \eqref{model} with $d=0,h,2h$. After translating by the endpoint centre, both endpoints are independent uniform circle points and, conditional on them, the middle point is uniform on the two halves of their sum. To have both endpoints in the required arc we integrate their coordinates over $[-s/2,s/2]^2$. Their real sum $z$ has unnormalized density $(s-|z|)_+$. The doubled middle arc has centre $1/2$ and length $2s$. Exactly one half is admitted when $|z|\ge1/2-s$ and neither otherwise, apart from boundary sets of measure zero. The resulting mass is
\[
 \frac12\int_{1/2-s\le |z|\le s}(s-|z|)\,dz
 =\frac12(2s-1/2)^2=2(s-1/4)^2.
\]
At $s=1/4$ delete all starting points of consecutive triples. This changes the set on a set of ordinary density zero and cannot create a new triple. Dilations by fixed primes and fixed shifts pull back density-zero sets to density-zero sets, so both hypotheses and all the asserted densities persist. This completes the proof of Theorem~\ref{upper}.

\section{What remains open in the argument}

For a fixed odd $h$, let $m_h(s)$ be the infimum, over the sets satisfying \eqref{weak} and \eqref{short}, of the lower limit in \eqref{lb}. We have shown that
\[
 \frac1{16}\le \frac{m_h(s)}{(s-1/4)^2}\le 2 \qquad (1/4<s\le1/2).
\]
Do the two arcs give the optimal leading constant as $s$ decreases to $1/4$? The local-minimum argument only uses the contributions from a subset of the centres. A proof of optimality require further information about the joint arrangement of the fibres.

For smooth numbers, the missing information is different. The model \eqref{model} has independent pairs at distinct shifts. For $s=1-\log 2$ it thus has the independent pair density $s^2$ at every nonzero step, while its triple density at step one is $2(s-1/4)^2<s^3$. Even adding all these pair densities to our two hypotheses does not force the predicted value $s^3$.

\subsection*{Provenance}
The starting problem arose in two contributions by the author as \texttt{csp233} to Goldbach Proofs, on \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/commit/b9c6b89cccd8f843f3afb695d5f32f1d81180cc5}{divisor regrouping} and \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/commit/a9c1aef87c6944be7261324aa4d9055ab48d1690}{prime separation}. Those formal lemmas concern a different reduction of the exact density problem. The arguments above build on the qualitative note \cite{X}.

\subsection*{AI assistance}
OpenAI Codex (GPT-6) generated the principal arguments and most of the text. It was also used to search the literature, check the proofs in a separate pass and prepare the manuscript. The new results here have not been formally verified in Lean.

\end{document}